\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Legendre pairs and prime length congruences for binomial convolutions},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]

\title[Legendre pairs and binomial convolutions]{Legendre pairs and prime length congruences for binomial convolutions}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 30, 2026}
\begin{document}
\begin{abstract}
We give a finite factorization modulo the square of an odd prime for a
two-variable generating polynomial associated with Zhi-Wei Sun's
binomial convolutions. A reversed truncation of a Legendre period enters at the
second digit. We identify its contribution with one entry of the
signed Verschiebung matrix of the Legendre family. At four pairs of parameters
this gives eight unweighted evaluations and eight linear weights,
including at supersingular primes. The complex multiplication calculations
reduce to isogenies of degrees seven, ten and twenty-two.
\end{abstract}
\maketitle
\tableofcontents

\newcommand{\sgnD}{\chi}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dR}{\mathrm{dR}}
\section{Introduction}

The conjecture numbers in this article refer specifically to Sun's 2019 list \cite{sun}. The recent result of Z.-H. Sun \cite{recentTail} on harmonic-number conjectures and the quartic sum at base $48^2$ concerns different sums.

Let $p$ be an odd prime. Write $\F_p$ for the field of $p$ elements,
$\Q_p$ for the $p$-adic field, $\Z_p$ for its ring of integers and
$v_p$ for the valuation normalized by $v_p(p)=1$. The symbol
$\leg{a}p$ is the Legendre symbol, equal to zero when $p\mid a$.
For a nonnegative integer $k$ and indeterminates $x,t$ put
\[
 B_k=\binom{2k}k,\qquad p_k(x)=\sum_{j=0}^k B_j^2 B_{k-j}x^{k-j},
 \qquad U_p(t,x)=\sum_{k=0}^{p-1} B_k p_k(x)t^k.
\]
Write $\theta_v=v\,d/dv$ for any variable $v$. For integers $P,Q,x,m$
with $p\nmid m$ consider
\[
 S=U_p(1/m,x),\qquad
 W=\left.(P\theta_t+Q)U_p(t,x)\right|_{t=1/m}
 =\sum_{k=0}^{p-1}(Pk+Q)\frac{B_kp_k(x)}{m^k}.
\]
We study parts (i) and (ii) of Conjectures 43, 44, 46 and 47 of
Zhi-Wei Sun \cite[pp.~37--41]{sun}. The two parts are indexed by
the letters a and b, respectively. As in Sun's formulas, all reductions
of rationals are after cancellation and the unweighted formulas are
congruences modulo $p^2$.

\subsection{Results}
For $D\in\{5,7,11\}$ use $I=\leg{-1}p$, $R=\leg2p$ and, in a row with parameter $D$,
$T=\leg Dp$. Put $d=7$ for $D=7$, and $d=2D$ otherwise.
For $p\nmid d$ write $\chi=\leg{-d}p$. When $\chi=1$, put
\[
 L_c=4cX^2-2p,\qquad p=cX^2+(d/c)Y^2,\qquad X,Y\in\Z .
\]
Take $c=1$ if $D=7$. If $D=5$ take $c=1$ for $T=1$ and $c=2$
for $T=-1$. If $D=11$ take $c=1$ for $R=1$ and $c=2$ for $R=-1$.
Indeed, in the last two cases the other character in Sun's tests is
$IR=T$ and $IT=R$, respectively, since $\chi=1$. Here we have used quadratic reciprocity in the forms
$\leg{p}7=\leg{-7}p$ and $\leg{p}{11}=\leg{-11}p$.
The construction below also gives the representations.

\begin{introtheorem}[Unweighted evaluations]\label{thtr}
For each row with $p\nmid md$, one has $S\equiv0\pmod{p^2}$ if
$\chi=-1$. For $\chi=1$ the last two columns give $S\bmod p^2$.
A dash means the case does not occur.
\[
\begin{array}{c|r r r|rr}
 &x&m&D&c=1&c=2\\\hline
43\mathrm a&-14&-225&7&L_1&-\\
43\mathrm b&18&289&7&L_1&-\\
44\mathrm a&-32&-576&5&I L_1&-I L_2\\
44\mathrm b&36&640&5&L_1&-L_2\\
46\mathrm a&-392&-6336&11&I L_1&-I L_2\\
46\mathrm b&396&6400&11&L_1&L_2\\
47\mathrm a&-896&-18432&7&R L_1&-\\
47\mathrm b&900&18496&7&L_1&-
\end{array}
\]
\proofto{traces}
\end{introtheorem}

\begin{introtheorem}[Linear weights]\label{thwt}
With the same parameters and only $p\nmid m$ required, one has
$W\equiv pC\pmod {p^2}$ with the following data.
\[
\begin{array}{c|r r|l}
 &P&Q&C\\\hline
43\mathrm a&17&-224&32(2I-9)\\
43\mathrm b&15&-256&-64(3+I)\\
44\mathrm a&20&-11&5I-16R\\
44\mathrm b&3&-2&-2T\\
46\mathrm a&5&-32&(5I-133T)/4\\
46\mathrm b&66&-427&-427\\
47\mathrm a&34&-7&R(9I-23)/2\\
47\mathrm b&24&-5&3I-8
\end{array}
\]
\proofto{weights}
\end{introtheorem}

\subsection{Prior results and scope}
Van Hoeij, Tsai and Ye \cite[Lemma~2.1 and Theorem~1.1]{vhty}
give an analytic factorization and establish the corresponding infinite
series for $1/\pi$. We use their factorization at the origin. A second
input is Beukers' theorem \cite[Theorem~1.4]{beukers} for a quotient
of two modular forms of weight one. Our argument passes from these
identities to two finite polynomials and calculates both columns of a
signed Verschiebung pullback modulo $p^2$ by an explicit square-zero
comparison. We compute the matrix before specializing,
so the argument includes the primes where a quotient of truncated series
would be undefined. Earlier applications of crystalline comparison to
binomial sums include \cite{digit}. The argument here is given for the
rank-two Legendre family, independently of the transfer theorems in
that preprint. We do not address the divisibilities for general lengths
in part (iii) of the four conjectures in this article.
The unweighted alternatives of Sun are indexed by nonzero character
values. When $p\mid d$ and $p\nmid m$, we retain the weighted
congruence and tabulate the actual unweighted residue separately.

\section{Proof strategy and dependencies}
For fixed $x$ the change of parameter in Section~\ref{finite} makes the
two arguments of a Legendre period proportional to the same variable.
The finite product then contains a correction with reversed coefficients.
Section~\ref{matrix} relates that correction and its derivative to
Verschiebung. Section~\ref{cm} gives a common elliptic curve for the two
arguments and identifies its second eigenspace. Sections~\ref{traces}
and~\ref{weights} separate the unweighted calculation from the cancellation
needed for the linear weights. The small primes are treated by direct
summation in Section~\ref{small}.

\begin{center}
\begin{tikzpicture}[node distance=4.2mm and 8mm,
 every node/.style={align=center,font=\small},
 block/.style={draw=black!65,rounded corners=2pt,text width=58mm,inner sep=4pt},
 ext/.style={block,draw=citeblue,dashed,text=citeblue},
 res/.style={block,fill=black!7,thick},
 arr/.style={-{Stealth[length=2mm]},draw=black!75}]
\node[ext] (aa) {Analytic factorization\\van Hoeij, Tsai and Ye \cite{vhty}};
\node[ext,right=of aa] (bb) {Period congruence \cite{beukers}\\and Tate formulas \cite{katz,advanced,aez}};
\node[block,below=of aa] (a) {Reversed coefficients\\Lemma~\ref{legfact}};
\node[block,below=of bb] (b) {Verschiebung and its derivative\\Proposition~\ref{mat}};
\node[block,below=of a] (d) {Product at fixed targets\\Equation~\eqref{first}};
\node[block,below=of b] (c) {Isogenies and the two eigenlines\\Lemma~\ref{eig}, \eqref{diag} and \eqref{anti}};
\node[block,text width=124mm,below=7mm of $(d.south)!0.5!(c.south)$] (u)
 {Evaluation on the two eigenlines for $p>17$ and direct sums in Section~\ref{small}};
\node[res,below=21mm of d] (e) {Norm calculation\\Theorem~\ref{thtr}};
\node[res,below=21mm of c] (f) {Determinant calculation\\Theorem~\ref{thwt}};
\draw[arr](aa)--(a);\draw[arr](bb)--(b);
\draw[arr](a)--(d);\draw[arr](b.south west)--(d.north east);\draw[arr](b)--(c);
\draw[arr](d)--(d|-u.north);\draw[arr](c)--(c|-u.north);
\draw[arr](e|-u.south)--(e);\draw[arr](f|-u.south)--(f);
\end{tikzpicture}

\small Dashed boxes indicate external inputs. Shading marks the two conclusions.
\end{center}

\section{A finite Legendre factorization}\label{finite}
Write
\[
 h=(p-1)/2,\quad f_j=B_j^2/16^j,\quad
 L(v)=\sum_{j\ge0}f_jv^j,\quad A(v)=\sum_{j=0}^{h}f_jv^j,
 \qquad A^*(v)=v^h A(1/v).
\]
The star denotes reversal in degree $h$. Take $w,r$ indeterminates
and set
\begin{equation}\label{param}
 t=\frac{w}{16(1+w)^2},\qquad x=2+r+r^{-1},\qquad
 s=wr,\quad z=w/r.
\end{equation}
Thus $s+z=w(x-2)$ and $sz=w^2$.

\begin{lemma}\label{legfact}
In the Laurent polynomial ring over $\Z/p^2\Z$ in $w,r$ with
$1+w$ inverted, one has
\begin{equation}\label{factor}
 U_p(t,x)\equiv\frac{1+w}{(1+w^p)^2}
 \big\{ A(s)A(z)+w^pA^*(s)A^*(z)\big\}.
\end{equation}
\end{lemma}
\begin{proof}
The factor $1+w^p$ is invertible in this ring. Indeed its reduction
modulo $p$ is $(1+w)^p$ and the ideal $(p)$ has square zero.
First, as formal series in $w$ over $\Q(r)$ we have
\begin{equation}\label{inf}
 \sum_{k\ge0}B_kp_k(x)t^k=(1+w)L(s)L(z).
\end{equation}
For $j\ge0$ define $(a)_j=\prod_{k=0}^{j-1}(a+k)$, with empty
product one. Write
$Z(v)={}_2F_1(1/4,1/4;1;v)=\sum_{j\ge0}(1/4)_j^2v^j/(j!)^2$. For clarity put
\[
 q_\pm=\frac{128t}{32tx-x+2\pm\sqrt{x(x-4)(1-64t)}}.
\]
By \cite[(2.1), (2.2) and (2.4)]{vhty}, near $t=0$ we have
\[
 \sum_{k\ge0}B_kp_k(x)t^k=\frac{Z(q_+)Z(q_-)}{\sqrt{1-16tx}}.
\]
All roots with constant
term one are expanded with that choice. We substitute \eqref{param},
using
$\sqrt{1-64t}=(1-w)/(1+w)$ and
$\sqrt{x(x-4)}=r-r^{-1}$. The two arguments become
$-4s/(1-s)^2$ and $-4z/(1-z)^2$, in either order. To see this,
multiply each denominator of (2.1) there by $(1+w)^2$.
The resulting expressions are $-2(1-wr)^2/r$ and
$-2r(1-w/r)^2$. Now
\[
 Z(-4v/(1-v)^2)=(1-v)^{1/2}L(v).
\]
For instance, putting $y=Z(-4v/(1-v)^2)/(1-v)^{1/2}$ in the
Gauss equation $q(1-q)Z''+(1-3q/2)Z'-Z/16=0$, with
$q'=-4(1+v)/(1-v)^3$, gives
$v(1-v)y''+(1-2v)y'-y/4=0$. Its solution at zero with value one
has coefficient ratio $(j+1/2)^2/(j+1)^2$. Since
$(1-s)(1-z)=(1+w)^2(1-16tx)$, the prefactors give \eqref{inf}.

Set $B=A(s)A(z)$ and $B^*=A^*(s)A^*(z)$ locally in this proof.
By $f_j\equiv\binom hj^2\bmod p$, we may write $B^*-B=pE$.
Also write $1+w^p=(1+w)^p+pJ$. Both $E$ and $J$ vanish at $w=-1$.
For $E$ this follows from $sz=1$ there, so reversal interchanges the
two factors and the monomials multiply to one. Expanding the right side
of \eqref{factor} gives
\[
 \frac{B}{(1+w)^{p-1}}
    +p\,\frac{w^pE-JB}{(1+w)^{2p-1}} .
\]
The common denominator therefore divides $(1+w)^{2p-2}$ and the
numerator with that denominator has degree at most $2p-2$.
Under $w\mapsto1/w$ the arguments become $1/z,1/s$, so $B,B^*$
interchange with a common factor $w^{1-p}$. Hence the original
expression is invariant. Its numerator is symmetric in degree $2p-2$.
A basis for such numerators is
$w^j(1+w)^{2p-2-2j}$ for $0\le j\le p-1$, as is seen by removing
successive lowest terms, each with leading coefficient one.
After division we thus have a polynomial in $16t$ of degree at most $p-1$.

At $w=0$ the terms of degree below $p$ in \eqref{factor} agree with
\eqref{inf} modulo $p^2$, since $p^2\mid B_j^2$ for $h<j<p$.
As $t=w/16+O(w^2)$, these coefficients determine the entire polynomial
in $t$ of degree at most $p-1$.
\end{proof}

The simultaneous substitution $w\mapsto-w$, $r\mapsto-r$ preserves
$s,z$ and sends $(x,m)$ to $(4-x,64-m)$ at $t=1/m$.
This is how the two parts of each conjecture will be treated together.

\section{The two entries of a Legendre matrix}\label{matrix}

\subsection{First-order pullback and the Legendre basis}
In Sections~\ref{matrix}--\ref{weights} assume $p>17$.
We need functorial pullback only modulo $p^2$. We construct it here
in degree one. This is the square-zero comparison familiar from
crystalline cohomology \cite{bo,stacks}. Giving the local calculation
will also determine the direction of transport.

\smallskip\noindent\emph{Pullback of a map defined on a reduction.}
Let $D$ be a ring, $J$ an ideal with $J^2=0$, and $X,Y$ smooth
separated schemes of finite type over $D$. A subscript $\mathrm{red}$
in this paragraph means base change to $D/J$. Write $H^1_{\dR}$
for relative algebraic de Rham cohomology over $D$. We construct a map
\[
 f^\star:H^1_{\dR}(Y/D)\longrightarrow H^1_{\dR}(X/D)
 \qquad\text{for } f:X_{\mathrm{red}}\longrightarrow Y_{\mathrm{red}} .
\]
Use affine open covers. On the cover $(V_i)$ of $Y$ a degree-one
\v Cech--de Rham cocycle consists of closed relative forms $\omega_i$
and functions $h_{ij}$ satisfying
\[
 dh_{ij}=\omega_j-\omega_i,\qquad h_{ij}+h_{jk}=h_{ik}.
\]
Coboundaries are $(db_i,b_j-b_i)$. This complex computes cohomology
because finite intersections are affine and the sheaves of relative
forms are quasi-coherent. Cover $X$ by affines $U_a$ so that $f$
carries the corresponding reduced opens into the reductions of
$V_{i(a)}$. Choose lifts $f_a:U_a\to V_{i(a)}$. They exist by
formal smoothness of the affine targets. All overlaps are respected
since the nilpotent thickenings do not change the underlying spaces.

On $U_a\cap U_b$ the difference $\delta_{ab}=f_b^*-f_a^*$ on
functions takes values in $J\mathcal O_X$. It is a derivation along
the common reduction, since products of two differences vanish.
Define its contraction by
\[
 D_{ab}(u\,dz)=f_a^*u\ \delta_{ab}(z).
\]
For a closed one-form $\omega$ we have
\begin{equation}\label{homo}
 f_b^*\omega-f_a^*\omega=dD_{ab}(\omega).
\end{equation}
In fact for $u\,dz$ the left side minus the right is
$\delta_{ab}(u)d f_a^*z-\delta_{ab}(z)d f_a^*u$,
the contraction of $du\wedge dz$. Here
$d(J\mathcal O_X)\subset J\Omega^1_{X/D}$ because the differential
is relative to $D$. Summing proves \eqref{homo}.

Use on $X$ the forms $f_a^*\omega_i$ and the transition functions
\[
 h'_{ab}=f_a^*h_{ij}+D_{ab}(\omega_j),\qquad i=i(a),\quad j=i(b).
\]
Equation~\eqref{homo} gives the required differential of $h'_{ab}$.
For $k=i(c)$ the triple-overlap difference is
\[
 h'_{ab}+h'_{bc}-h'_{ac}
 =\delta_{ab}(h_{jk})+D_{ab}(\omega_j-\omega_k)=0
\]
since $D_{ac}=D_{ab}+D_{bc}$. A coboundary maps to the coboundary
of $f_a^*b_i$. Two choices of lifts or of the covering of $X$
give the same class by using both covers as one indexed cover and
restricting the resulting cocycle. Refining the target cover and
restricting lifts on the source does not change the formulas. This
also proves independence of the target cover by common refinement.

For $g:Y_{\mathrm{red}}\to Z_{\mathrm{red}}$ choose compatible
covers and use the lifts $g_i f_a$ of $gf$. On forms the contraction
of the composite is
\[
 D^{gf}_{ab}=D^f_{ab}\,g_i^*+ f_a^*D^g_{ij}.
\]
This follows on functions by subtracting the compositions and dropping
the product of the two differences. It then follows on one-forms by
the defining rule. When this identity is applied to the transition
functions, one uses
$g_j^*\omega-g_i^*\omega=dD^g_{ij}(\omega)$ and
$D^f_{ab}(J\Omega^1_{Y/D})=0$. Thus
$(gf)^\star=f^\star g^\star$.
A global lift gives ordinary pullback because the contractions vanish
for its restrictions. The construction commutes with change of the
base ring and reduction of the cocycles. In particular the identity
on a common reduction gives inverse comparison maps between two lifts.
We also write $f^*$ for $f^\star$ when the two lifts are specified.

\smallskip\noindent\emph{An explicit basis.}
For any $v$ with $v,1-v$ invertible over a ring in which $2,3$
are units, use the smooth projective Legendre curve
\[
 E_v:\quad Y^2=X(X-1)(X-v),\qquad \eta_v=dX/Y.
\]
The discriminant is $16v^2(1-v)^2$. Write $x_0=X-(1+v)/3$.
One affine chart is the finite equation displayed above. The other has
coordinates $X^{-1},Y/X^2$ and contains infinity. The differential
$\eta_v$ is nowhere vanishing. At a finite branch point use
$2\,dY/(3X^2-2(1+v)X+v)$, and on the other chart use
$-d(X^{-1})/(Y/X^2)$ with the analogous branch-point rule.
On the overlap the regular functions are Laurent polynomials in $X$
plus $Y$ times such polynomials. Modulo functions on the two charts
only the class of $Y/X$ remains, since the second chart supplies
all $YX^j$ with $j\le-2$. Thus $H^1(\mathcal O)$ is free on $Y/X$.
The same chart calculation gives constant global functions and shows
that global one-forms are multiples of $\eta_v$.

To represent $x_0\eta_v$ in de Rham cohomology use it on the first
chart and subtract $d(2Y/X)=(X-v/X)\eta_v$ on the second. The
remaining form is regular there and the transition function is
$-2Y/X$. This gives a lift of a basis of $H^1(\mathcal O)$.
The kernel of the forgetful map to $H^1(\mathcal O)$ consists
precisely of global differentials, since global functions are constant.
Hence $\eta_v,x_0\eta_v$ give a free basis compatible with arbitrary
change of rings. Define a second basis $\eta_v,e_v$ by
\begin{equation}\label{gm}
 e_v=\frac{X-v}{2(v-1)}\eta_v=(u_v+j_v x_0)\eta_v,\qquad
 u_v=\frac{1-2v}{6(v-1)},\quad j_v=\frac1{2(v-1)} .
\end{equation}
Here and below a differential with this principal part denotes its
class obtained by the two-chart prescription. The multiplier $j_v$
is a unit.

The pullback is additive in homomorphisms of the reduced elliptic
curves. Here are details needed for that assertion. In degree one the
cohomology of the product of two such curves is the direct sum of
the two pullbacks. Indeed the same holds for $H^1(\mathcal O)$,
by tensoring the two affine \v Cech complexes. Each complex splits
over the base ring into its cohomology and a contractible summand,
by the Laurent monomials above. Global one-forms on the product are
the constant linear combinations of the pullbacks of the generators,
since the product has constant global functions and its sheaf of
one-forms splits accordingly. They are closed. Together with the
two lifts of the generators of $H^1(\mathcal O)$ this proves the
assertion. In the direct sum, pullback by addition has both components
equal to the identity, as one sees by restricting to the two axes.
Applying functoriality to the pair of morphisms followed by addition
now gives
\begin{equation}\label{addpull}
 (f+g)^*=f^*+g^*,\qquad [n]^*=n\,\mathrm{id}
\end{equation}
where $[n]$ is multiplication by $n$. The zero map factors through
the base and has zero pullback in degree one.

\smallskip\noindent\emph{Transport of a regular differential.}
If $\delta\in J$ and $J^2=0$, the identity of the reductions gives
a transport from $E_{v+\delta}$ to $E_v$ on cohomology. Its effect is
\begin{equation}\label{transreg}
 \eta_{v+\delta}\longmapsto\eta_v+\frac{\delta}{v}e_v .
\end{equation}
We check the sign directly. On the first chart above put
\[
 f(X)=\frac{X(X-1)}{v(v-1)},\quad
 h(X)=\frac{3X+v-2}{2v(v-1)},\qquad
 X'=X+\delta f(X),\quad Y'=Y(1+\delta h(X)).
\]
If $g(X)=X(X-1)(X-v)$, then
$2h g=f g'-X(X-1)$. Thus $X',Y'$ solve the equation with parameter
$v+\delta$. The pullback of the regular differential on this chart is
\[
 \big(1+\delta(f'-h)\big)\eta_v
 =\left(1+\delta\,\frac{X-v}{2v(v-1)}\right)\eta_v.
\]
On the second chart omit $X=v$ and take $X'=X$ and
$Y'=Y(1-\delta/(2(X-v)))$. These formulas are regular there in
the reciprocal coordinates. On the overlap the extra transition
function computed by the contraction is
\[
 -\frac{\delta f(X)}{Y}
 =-\frac{\delta Y}{v(v-1)(X-v)}.
\]
The expression follows first where $Y$ is invertible and extends
across its zeros by the equation of the curve. The expected transition
function for the right side of \eqref{transreg} is
$-\delta Y/(v(v-1)X)$. Their difference
$-\delta Y/((v-1)X(X-v))$ extends over the restricted second chart,
including infinity. Subtract its coboundary there. The first-chart
forms already agree, and the cocycle relation makes the second-chart
forms agree on the overlap and hence everywhere. This proves
\eqref{transreg}. In particular $e_v$ is the Gauss--Manin derivative
of $\eta_v$ along $\theta_v$.

Here is a useful chain rule, including the case of a variable target.
Suppose an actual morphism $h:E_b\to E_v$ is defined over $D$,
$h^*\eta_v=G\eta_b$, and $\partial$ is a derivation of $D$.
Apply \eqref{transreg} to the two maps
$D\to D[\epsilon]/(\epsilon^2)$ given by $x\mapsto x$ and
$x\mapsto x+\epsilon\partial x$, taking the square-zero ideal
$(\epsilon)$. The two base changes of $h$ reduce to the same
morphism modulo $\epsilon$, so comparing first and then pulling back
gives the same map as pulling back and then comparing. Equality of
the $\epsilon$ coefficients reads
\begin{equation}\label{chainrule}
 \frac{\partial v}{v}\,h^*e_v
  =(\partial G)\eta_b+G\,\frac{\partial b}{b}e_b .
\end{equation}
We will use this calculation for an actual lifted isogeny at the cusp.
It does not require treating $(p,\epsilon)$ as a square-zero ideal.

\smallskip\noindent\emph{The map to be evaluated.}
Take
\[
 \mathcal B=(\Z/p^2\Z)[v,1/v,1/(1-v)],\qquad J=(p).
\]
On the reduction modulo $p$ write $E_v^{(p)}$ for the base change
by the $p$th power map on functions. Let
$F:E_v\to E_v^{(p)}$ be relative Frobenius and
$V:E_v^{(p)}\to E_v$ its dual, Verschiebung. We use the usual identities
$VF=FV=[p]$ on the respective curves \cite[Chap.~III, \S\S4--6]{silver}.
For $\tau\equiv v^p\bmod p$ the target of the pullback $V^*$ can be
represented on $E_\tau$. With $I=\leg{-1}p$ as in the introduction set
\[
 M_{v,\tau}=I V^*:H^1_{\dR}(E_v)\longrightarrow H^1_{\dR}(E_\tau).
\]
The factor $I$ will be explained below. Write $M_v$ when the target
is understood. We first take $\tau=v^p$ over $\mathcal B$.
All entries then belong to $\mathcal B$ by the local construction and
the two free bases. We may specialize the entries wherever $v,1-v$
are units. Changing the target lift uses the identity on its
reduction. These operations commute by functoriality.

\subsection{Calculation at the cusp}
Let $\ii=\sqrt{-1}$ with positive imaginary part and $\zeta$ be in
the complex upper half-plane. For $q=\exp(2\pi\ii\zeta)$ put
$v=v(q)=\lambda(2\zeta)$ with $\lambda$ the modular lambda function.
The Legendre example in \cite[\S1 and Appendix B]{beukers} gives
\[
 v(q)=16q\prod_{n\ge1}\frac{(1+q^{2n})^{16}}{(1+q^n)^8},
 \qquad L(v(q))=\Theta(q)^2,\qquad \Theta(q)=\sum_{m\in\Z}q^{m^2}.
\]
Write $\varphi=v(q^p)$. For calculations modulo $p^2$ use the ring
$\mathcal R=(\Z/p^2\Z)((q))$, in which $\varphi\equiv v^p\bmod p$.
Substitution embeds $\mathcal B$ in $\mathcal R$. Modulo $p$ this
follows from the distinct initial orders of the powers of $v$ and
the invertibility of $v,1-v$. If an element maps to zero modulo
$p^2$, it is therefore $p$ times another element. The image of
that element lies in the annihilator of $p$, namely $p\mathcal R$.
Applying injectivity modulo $p$ again proves the assertion.
This permits us to compute the two columns with target $v^p$ by
expansion at the cusp. First we use the more convenient target
$\varphi$ and keep track of the change of lift.

\smallskip\noindent\emph{Ordering of the roots and normalization.}
Use the Tate curve with parameter $Q=q^2$ and multiplicative
coordinate $a$. In its usual Weierstrass equation the abscissa and
differential are \cite[Chap.~V, \S3]{advanced}
\[
 x(a)=\sum_{n\in\Z}\frac{Q^n a}{(1-Q^n a)^2}
             -2\sum_{n\ge1}\frac{n Q^n}{1-Q^n},\qquad
 \frac{dx}{2y+x}=\frac{da}{a}.
\]
After completing the square by $y'=y+x/2$ and translating $x$ by
a constant to $x'$, the equation is $y'^2=\prod_{i=1}^3(x'-e_i)$.
Order the abscissas of the three nonzero two-torsion points as
\[
 e_1=x'(q),\qquad e_2=x'(-1),\qquad e_3=x'(-q).
\]
Since $z/(1-z)^2$ is unchanged by $z\mapsto1/z$, the terms at
negative indices can be expanded at $q=0$. Before the translation
we obtain $x(q)=2q+O(q^2)$, $x(-1)=-1/4+O(q^2)$ and
$x(-q)=-2q+O(q^2)$. In particular the differences are units
in $\mathcal R$. On the complex torus $\C^\times/q^{2\Z}$ the
six possible parameters from ordering the three roots are, by the
definition of modular lambda,
\[
 v,\quad 1-v,\quad 1/v,\quad 1/(1-v),\quad (v-1)/v,\quad v/(v-1).
\]
Only the first starts with $16q$. Therefore
$(e_3-e_1)/(e_2-e_1)=v$. This identity near the complex cusp is
an identity of Laurent expansions with $p$-integral coefficients,
so holds in $\mathcal R$.

The difference of the two Tate series gives the exact sign needed
for the twist. More precisely,
\begin{equation}\label{tatefour}
 -4(e_2-e_1)=1+8\sum_{\substack{m\ge1\\m\ {\rm odd}}}
             \frac{q^m}{(1-q^m)^2}
       +8\sum_{\substack{m\ge1\\m\ {\rm even}}}
             \frac{q^m}{(1+q^m)^2}
       =\Theta(q)^4.
\end{equation}
Indeed the term $a=-1$, $n=0$ accounts for the constant, and
pairing inverse arguments gives the two sums. For the last equality
use Jacobi's four-square formula \cite{aez}. In the two sums the
contribution at index $n=md$ after division by $8$ is $d$ for
odd $m$ and $(-1)^{d-1}d$ for even $m$. Write $n=2^b t$ with
$t$ odd. For each $d_0\mid t$, sum over $d=2^j d_0$,
$0\le j\le b$. The result is $d_0$ if $b=0$ and
$(2^b+1-\sum_{j=1}^{b-1}2^j)d_0=3d_0$ otherwise. This gives
precisely $\sum_{d\mid n,\,4\nmid d} d$.

Over the finite faithfully flat \'etale algebra obtained by adjoining
a root $\ii$ of $\ii^2=-1$ to $\mathcal R$, choose the two scalings
\[
 u=\ii L(v)/2,\qquad u'=I\ii L(\varphi)/2.
\]
Equation~\eqref{tatefour} says $u^2=e_2-e_1$, and the same calculation
at $q^p$ gives the target difference $(u')^2$. Since $\ii^p=I\ii$,
we have $u'\equiv u^p\bmod p$. The coordinates
\[
 X=(x'-e_1)/u^2,\qquad Y=y'/u^3
\]
identify the Tate curve with $E_v$ and give $\eta_v=2u\,da/a$.
For the Tate curve of parameter $Q^p$ the analogous formula with
$u'$ gives $\eta_\varphi=2u'\,da'/a'$.

\smallskip\noindent\emph{The two isogenies.}
On multiplicative parameters the maps from $Q$ to $Q^p$ and back
are $a\mapsto a^p$ and $a'\mapsto a'$, the latter taken modulo
$Q^{\Z}$. These are the quotient by $\mu_p$ and its dual
\cite[\S1.3, p.~246]{katz}. Their composites are multiplication
by $p$. Write $x_Q$ for the displayed Tate abscissa and $y'_Q$ for its completed ordinate.
The first map reduces to relative Frobenius. To see the compatibility
of the coordinates, work on a field component after reduction modulo
$p$ and put $T=a-1$. The Tate abscissa $x_Q(1+T)$ is a Laurent
series with a double pole at $T=0$. Its coefficients are obtained by
pairing positive and negative indices in the displayed Tate series.
For the completed ordinate $y'_Q=y_Q+x_Q/2$ we have
\[
 2y'_Q(1+T)=(1+T)\frac{d}{dT}x_Q(1+T).
\]
Consequently the two series on the curve of parameter $Q^p$ are
obtained by taking the $p$th powers of the coefficients of the source
series. Indeed the coefficients before reduction are defined over
$\Z[1/2]$ as series in $Q$, and the integer multipliers from formal
differentiation reduce to elements of the prime field. The derivative
here is taken \emph{before} substitution of the multiplicative
parameter. Substitution of $a'=a^p$ now sends $T'=a'-1$ to $T^p$,
so the target abscissa and completed ordinate pull back to
$x_Q(1+T)^p$ and $y'_Q(1+T)^p$. In the Legendre abscissa the
translation cancels, since $x'-e_1=x_Q(a)-x_Q(q)$.
As $u'\equiv u^p\bmod p$, the two Legendre coordinates pull back
to $X^p,Y^p$. This is the relative Frobenius map. Equality of these
Laurent expansions determines the rational functions on each special
fibre because the local ring of the smooth integral curve embeds in
its completion. The maps then agree everywhere by separatedness.
If $\overline h$ denotes the reduction of the second map, we have
$\overline h F=[p]=VF$. Relative Frobenius is faithfully flat, so
$\overline h=V$. Thus the second map $h:E_\varphi\to E_v$ lifts $V$.

As the second map pulls $da/a$ back to $da'/a'$, the first column is
\begin{equation}\label{gcol}
 M_{v,\varphi}\eta_v=Ih^*\eta_v=G\eta_\varphi,\qquad
 G=Iu/u'=L(v)/L(\varphi).
\end{equation}
Both periods are units here. For a unit $w$ write
$\partial\log w=(\partial w)/w$, with no choice of a logarithm.
On $\mathcal R$ use the derivation
$\theta_v=(\theta_q\log v)^{-1}\theta_q$, extended by
$\theta_v\ii=0$. This makes sense since $\theta_q\log v$ has
constant term one. It restricts to $v\,d/dv$ on $\mathcal B$
and sends $\varphi$ into $p\mathcal R$. Equation~\eqref{chainrule}
for $h$ now yields
\begin{equation}\label{gcoltwo}
 M_{v,\varphi} e_v=(\theta_vG)\eta_\varphi+
                  G(\theta_v\log\varphi)e_\varphi.
\end{equation}
Both equalities descend to $\mathcal R$ because the left sides
are the base changes of the pullbacks defined by $V$ for these lifts,
the right sides have coefficients in $\mathcal R$, and the extension
is faithfully flat. In particular the same sign $I$ is used for
both columns at all specializations.

For the level-four parameter $v/16$ the weight-one form above has
character $(-4/\cdot)$, with a single zero of order $1/2$ at the pole
of the Hauptmodul. It is the eta quotient
$\eta(2\zeta)^{10}/(\eta(\zeta)^4\eta(4\zeta)^4)$, where $\eta$
here denotes Dedekind's function. These are the Legendre data
of Assumption (I) of \cite{beukers}, and the series in $v/16$
has the integral coefficients $B_j^2$. Since $p\nmid4$,
\cite[Theorem~1.4]{beukers} gives
\begin{equation}\label{bq}
 L(v)\equiv A(v)L(\varphi)\pmod{p^2}.
\end{equation}
The truncation there includes $h<j<p$, which contribute zero at
this precision.

\subsection{Recovering the other coordinate}
The identity needed in addition to \eqref{bq} is
\begin{equation}\label{other}
 A(v)(\varphi-v^p)\equiv 2v^p(A(v)-A^*(v))\pmod{p^2}.
\end{equation}
We prove it directly. Write $q_p(c)=(c^{p-1}-1)/p$ for $p\nmid c$ and
$H_h=\sum_{j=1}^h 1/j$. Since
$\binom pj\equiv p(-1)^{j-1}/j\bmod p^2$ for $0<j<p$, summation gives
$2q_p(2)\equiv-H_h\bmod p$, using
$\sum_{j=1}^{p-1}1/j\equiv0$. More explicitly,
\[
 \frac{2^p-2}{p}\equiv\sum_{j=1}^{p-1}\frac{(-1)^{j-1}}j
 =\sum_{j=1}^{p-1}\frac1j-2\sum_{j=1}^h\frac1{2j}\equiv-H_h\pmod p.
\]
Thus $\prod_{j=1}^h(1-p/j)^2\equiv1-2pH_h
\equiv1+4p q_p(2)\equiv2^{4(p-1)}\bmod p^2$, giving
\[
 f_h=\frac{\prod_{j=1}^h(1-p/j)^2}{4^{p-1}}
 \equiv 4^{p-1}\pmod{p^2}.
\]
For $0\le j\le h$ put
$D_j=\sum_{k=0}^{j-1}(1/(k+1/2)-1/(k+1))$.
By reversing the factors in the rising factorial
$(a)_j$, one obtains
\[
 f_{h-j}=f_h\left(\frac{(1/2-p/2)_j}{(1-p/2)_j}\right)^2
 \equiv f_j(1+p q_p(4)-pD_j).
\]
For $i\ge0$, removing multiples of $p$ from the three factorials of
$\binom{2pi}{pi}$ leaves a quotient congruent to one modulo $p^2$.
Each block $\prod_{a=1}^{p-1}(bp+a)$ reduces to $(p-1)!$ at that
precision since the sum of the reciprocal residues is zero modulo $p$.
Hence $f_{pi}\equiv f_i(1-pi q_p(16))$. Multiplying by
$((1/2+pi)_j/(1+pi)_j)^2$ now gives
\[
 f_{pi+j}\equiv f_i\bigl(f_j+2i(f_j-f_{h-j})\bigr)
        \quad(0\le j\le h).
\]
Indeed the factor for the last $j$ indices has expansion
$f_j(1+2piD_j)\bmod p^2$. The correction after multiplying by the
first block is $pi f_if_j(2D_j-q_p(16))$. This equals
$2if_i(f_j-f_{h-j})$ modulo $p^2$ since
$q_p(16)\equiv2q_p(4)\bmod p$. For $h<j<p$ the additional
numerator has a factor divisible by $p$ before squaring.
Summation in blocks gives
\[
 L(v)\equiv A(v)L(v^p)+2(A(v)-A^*(v))v^p L^\prime(v^p).
\]
Subtract this from \eqref{bq} after expanding $L(\varphi)$ at $v^p$.
The factor $L'(v^p)$ has constant term $1/4$, so cancellation gives
\eqref{other}.

\subsection{Transport and differentiation}
\begin{proposition}\label{mat}
Let $v,1-v$ be units in an unramified extension of $\Z_p$, and
let $\tau\equiv v^p\bmod p$. In the bases $\eta,e$ define
\[
 Q_v=\left(\frac{v^p}{\tau}-1\right) A(v)+2(A(v)-A^*(v)).
\]
Then $Q_v\equiv0\bmod p$ and
\begin{align}
 M_v\eta_v&\equiv A(v)\eta_\tau+Q_v e_\tau,\label{row1}\\
 M_v e_v&\equiv(\theta_v A(v))\eta_\tau+(\theta_vQ_v)e_\tau
            \pmod{p^2},\label{row2}
\end{align}
where the target $\tau$ is held fixed during differentiation.
\end{proposition}
\begin{proof}
First take $\tau=v^p$. Put
\[
 B_{\rm rev}=2(A-A^*),\qquad \delta=\varphi/v^p-1.
\]
Here $B_{\rm rev}\in p\Z_p[v]$ by the coefficient reversal in
the preceding subsection, and $\delta\in p\mathcal R$.
Transport \eqref{gcol} and \eqref{gcoltwo} from $\varphi$ to $v^p$
by \eqref{transreg}. We have $\eta_\varphi\mapsto
\eta_{v^p}+\delta e_{v^p}$ and $e_\varphi\mapsto e_{v^p}\bmod p$.
The latter precision suffices since $\theta_v\log\varphi$ is
divisible by $p$. The matrix, whose columns correspond in order to
$\eta_v,e_v$, is therefore
\[
 \begin{pmatrix}
 G&\theta_vG\\
 G\delta&\delta\theta_vG+G\theta_v\log\varphi
 \end{pmatrix}.
\]
By \eqref{bq} and \eqref{other} the first column is $(A,B_{\rm rev})^t$.
Since $\theta_v$ preserves $p\mathcal R$ and $(p\mathcal R)^2=0$,
\[
 \theta_v\log\varphi=p+\frac{\theta_v\delta}{1+\delta}
                     =p+\theta_v\delta,\qquad
 \delta\theta_vG+G\theta_v\log\varphi=pA+\theta_v B_{\rm rev}.
\]
Thus over $\mathcal R$ the matrix is the image of
\[
 \begin{pmatrix}A&\theta_v A\\
 B_{\rm rev}&pA+\theta_v B_{\rm rev}\end{pmatrix}.
\]
The original pullback with target $v^p$ is defined over $\mathcal B$.
Injectivity of $\mathcal B\to\mathcal R$ now identifies its two
columns on the entire base. No inversion of $A$ occurs, so the
formula holds also at its roots modulo $p$.

Now specialize and transport from $v^p$ to $\tau$. Set
$\Delta=v^p/\tau-1$. The Taylor correction sends $\eta_{v^p}$ to
$\eta_\tau+\Delta e_\tau$ modulo $p^2$. The correction to $e_{v^p}$
can be omitted in both columns since both its coefficients are
multiples of $p$. The first column now gives $Q_v=B_{\rm rev}+\Delta A$.
The coefficient of $e_\tau$ in the second becomes
\[
 pA+\theta_v B_{\rm rev}+\Delta\,\theta_v A
   \equiv \theta_v B_{\rm rev}+p(1+\Delta)A+\Delta\,\theta_v A
   =\theta_v Q_v\pmod{p^2}.
\]
The last equality differentiates the formula with $\tau$ held fixed
and then evaluates at the centre. In particular $\theta_v Q_v$ is
divisible by $p$. This proves \eqref{row2}.
\end{proof}

\subsection{An independent determinant calculation}
The term $pA$ from the moving target matters even when $\Delta=0$.
We verify the determinant of \eqref{row1}--\eqref{row2} directly.

\begin{lemma}\label{wrons}
For every odd prime $p$, set
\[
 D_p=pAA^*+2(A^*\theta_v A-A\theta_v A^*).
\]
In $(\Z/p^2\Z)[v]$ one has $(1-v)D_p=p(1-v^p)$.
\end{lemma}
\begin{proof}
Put $\mathcal D=\theta_v^2-v(\theta_v+1/2)^2$. The coefficient
recurrence for $f_j$ gives
$\mathcal D A=-(h+1/2)^2 f_h v^{h+1}\equiv0\bmod p^2$.
In Laurent polynomials in $v^{1/2}$ take
$Z_0=v^{-1/2}A(1/v)=v^{-p/2}A^*$. Replacing $\theta_v$ by
$-\theta_v-1/2$ under this substitution gives
$\mathcal D Z_0=-v^{1/2}(\mathcal D A)(1/v)\equiv0$.
Consequently $W_0=A\theta_v Z_0-Z_0\theta_v A$ satisfies
\[
 (1-v)\theta_v W_0
   =(1-v)(A\theta_v^2Z_0-Z_0\theta_v^2 A)
   \equiv v W_0,\qquad
 W_0=-\tfrac12v^{-p/2}D_p .
\]
Thus $\theta_v((1-v)v^{-p/2}D_p)\equiv0$. Writing
$(1-v)D_p=\sum_{j=0}^p d_jv^j$ gives $(j-p/2)d_j\equiv0$.
For $1\le j<p$ this forces $d_j\equiv0$. The two extreme
coefficients are $pf_h$ and $-pf_h$, respectively, since the
derivative terms cancel at the top degree. As $f_h\equiv1\bmod p$,
this proves the claim.
\end{proof}

Indeed $A\theta_vQ_v-Q_v\theta_v A=D_p+pA((1+\Delta)A-A^*)$.
The second term vanishes modulo $p^2$, since
$\Delta\equiv0$ and $A^*\equiv A$ modulo $p$.
The lemma therefore proves, including at the zeros of $A$ modulo $p$,
\begin{equation}\label{det}
 \det M_v\equiv p\,\frac{1-v^p}{1-v}
           \equiv p\,\frac{1-\tau}{1-v}\pmod{p^2}.
\end{equation}

For instance take $p=19$, $v=3$ and $\tau=v^p$. Reducing the ten
coefficients $f_0,\ldots,f_9$ modulo $361$ gives
\[
 (A,Q_v,\theta_v A,\theta_v Q_v)\equiv(91,57,19,266)\pmod{361}.
\]
The determinant is $91\cdot266-57\cdot19\equiv19\bmod361$.
Deleting $pA$ from the second column would change it to
$19-19\cdot91^2\equiv76\bmod361$.

\section{A common curve for each pair}\label{cm}

\subsection{Arguments and fields}
Choose positive real $\beta=\sqrt2$, $\gamma=\sqrt D$ for writing
the algebraic numbers. Fix an embedding of
$\Q(\ii,\beta,\gamma)$ in an unramified extension of $\Q_p$,
possible since $p>17$. Arithmetic Frobenius $\sigma$ on this field
acts on $(\ii,\beta,\gamma)$ by the signs $(I,R,T)$. From now on
use $\tau=\sigma v$ at each centre $v$ in Proposition~\ref{mat}.
The target is still fixed when taking a derivative.

For the first member of each pair use
\[
\begin{array}{c|cc}
 &f&g\\\hline
43&1/4&\beta(3+\gamma)/2\\
44&\beta\gamma-3&3+2\beta\\
46&10-3\gamma&3\gamma+7\beta\\
47&17-12\beta&15+4\beta\gamma
\end{array}
\qquad
\begin{aligned}
 a&=fg,& b&=f/g,\\
 s&=a^2,& z&=b^2,\\
 w&=-ab,& r&=-g^2 .
\end{aligned}
\]
Indeed $2-(g^2+g^{-2})=x$ and $-16(f^{-1}-f)^2=m$,
which follow by multiplying out using $\beta^2=2,\gamma^2=D$.
Put $y=w$ in part a and $y=-w$ in part b.
In part b also change the sign of $r$ in \eqref{param}, so $s,z$
remain the same. For both members $t=y/(16(1+y)^2)$.
In particular $16(1+y)^2/y=m$ and $-16(1-y)^2/y=64-m$
are units. Indeed the eight values of $m$ in Theorem~\ref{thtr}
have no prime divisor greater than $17$, and $64-m$ is the companion
value. Also $y$ is a unit, since the four values of $f^{-1}$ are
$4,\beta\gamma+3,10+3\gamma,17+12\beta$ in that order.
It follows that $1+y$ and $1-y$ are units, as are
$1+y^p\equiv(1+y)^p\bmod p$ and $1+\sigma y$.

Define the common parameter $\lambda_0$ by
\[
 \lambda_0=
 \begin{cases}
 (8-3\gamma)/16 & (D=7),\\
 ((\beta\gamma-3)(3-2\beta))^2 &(D=5),\\
 ((10-3\gamma)(3\gamma-7\beta))^2 &(D=11).
 \end{cases}
\]
To check the relations use $g^{-1}=\beta(3-\gamma)/2$,
$3-2\beta$, $3\gamma-7\beta$, $15-4\beta\gamma$, respectively.
They give
\begin{alignat*}{3}
 43:\quad &\lambda_0=1-s=z,\\
 44,46:\quad &\lambda_0=((1-a)/(1+a))^2=z,
       &\quad & b=(1-a)/(1+a),\\
 47:\quad &\lambda_0=((1-a)/(1+a))^2=4b/(1+b)^2 .
\end{alignat*}
For the last equality one can set $c_1=(1-a)/(1+a)$,
$c_2=(1-b)/(1+b)$. Then $c_1c_2=1/16$,
$c_1+c_2=3\beta/4$, and $0<b<a<1$ by substitution.
Thus $c_1^2+c_2^2=1$ and $c_1^2c_2^2=1/256$. The smaller
root of $u^2-u+1/256=0$ is $(8-3\gamma)/16$, and
$1-c_2^2=4b/(1+b)^2$.
All the displayed arguments $v=s,z,\lambda_0$ and $1-v$ are units.
For $D=7$ use $\lambda_0(1-\lambda_0)=1/256$.
For the other cases $a,b$ are units and $(1-a)/(1+a)=b$,
so $1-a$ and $1+a$ are units since their sum is $2$.
The same holds on reversing $a,b$. In row 47 each squared ratio
is a unit and the same sum argument applies.

\subsection{An endomorphism and its second eigenline}
In this subsection write $t_0=\lambda_0$, let $\alpha=\ii\sqrt d$
with $\sqrt d=\gamma$ for $D=7$ and $\sqrt d=\beta\gamma$ otherwise,
and use $x_0=X-(1+t_0)/3$. The short equation is
\[
 Y^2=x_0^3+P_0x_0+Q_0,\quad
 P_0=t_0-\frac{(1+t_0)^2}3,\quad
 Q_0=\frac{t_0(1+t_0)}3-\frac{2(1+t_0)^3}{27}.
\]

\begin{lemma}\label{eig}
There is a degree-$d$ endomorphism of $E_{t_0}$ acting by $\alpha$
on $\eta_{t_0}$ and by $-\alpha$ on
$\nu_{t_0}=e_{t_0}-\ell_0\eta_{t_0}$.
The values of $\ell_0$ and an auxiliary coefficient $\rho$ are
\[
\begin{array}{c|l|l}
d&\rho&\ell_0\\\hline
7& -9\gamma/8&15/2-20\gamma/7\\
10& -1500+1060\beta-672\gamma+474\beta\gamma
   &-1/4-\beta/4+7\beta\gamma/40\\
22&-457908-323796\beta+138064\gamma+97626\beta\gamma
   &-1/4+23\gamma/22-61\beta\gamma/88
\end{array}
\]
\end{lemma}
\begin{proof}
We give finite polynomial certificates in recurrence form.
The calculation is in $\Q[\beta,\gamma]$ with the two square
relations above. For a variable $X_0$ construct monic polynomials
$N,B$ of degrees $d,d-1$ satisfying
\begin{equation}\label{cert}
 (X_0^3+P_0X_0+Q_0)(N'B-NB')^2
   =B(N^3+d^2P_0NB^2-d^3Q_0 B^3).
\end{equation}
Here are full arithmetic instructions to obtain and check the
certificates, including the coefficient needed for the eigenline.
To derive the recurrence take $q$ here as a fresh variable $1/X_0$.
For a quotient of the form $J=X_0 H(q)$ the derivative is
$J'=H-qH'$, where the two derivatives are taken in $X_0$ and $q$,
respectively. Divide \eqref{cert} by $B^4 X_0^3$ and formally set
$J=N/B$. This yields the expression below, which must vanish.
For a polynomial $H$ in $q$ write $[q^j]H$ for its coefficient of
$q^j$ and put
\[
 \mathcal E(H)=(1+P_0q^2+Q_0q^3)(H-qH')^2
           -H^3-d^2P_0q^2H+d^3Q_0q^3.
\]
Start with $h_0=1$. For $j=1,\ldots,2d-1$ set
\[
 h_j=\frac{[q^j]\mathcal E(\sum_{i<j}h_iq^i)}{2j+1}.
\]
Indeed adding $h_jq^j$ changes that coefficient by
$(2(1-j)-3)h_j=-(2j+1)h_j$, so $h_1=0$.
Writing $H=N/(X_0B)$, multiply $H$ by the reversed polynomial
$q^{d-1}B(1/q)$. The product must have degree at most $d$ since
it equals $q^dN(1/q)$. Thus for $d<j<2d$ solve the $d-1$ equations
\[
 \sum_{i=1}^{d-1}h_{j-i}b_i=-h_j,
 \qquad b_0=1 .
\]
Now put
\[
 B=\sum_{i=0}^{d-1} b_i X_0^{d-1-i},\qquad
 N=\sum_{j=0}^{d} X_0^{d-j}
   \sum_{i=0}^{\min(j,d-1)} b_i h_{j-i}.
\]
The checks after substitution are recorded below. For the rank check,
process columns from the first to the last, interchanging the pivot
row with the first row at or below it having a nonzero entry in the
column. Divide by the pivot and eliminate the column in all other
rows. For the greatest common divisor use successive polynomial
remainders. For the last column check every coefficient from $0$
through $4d-1$, using convolution for multiplication.
\[
\begin{array}{c|c|c|c|c}
d&\text{pivots}&\deg\gcd(N,B)&-b_1&
  \#\text{nonzero coefficients in the difference in \eqref{cert}}\\\hline
7&6&0&\rho&0\\
10&9&0&\rho&0\\
22&21&0&\rho&0
\end{array}
\]
These finite identities, implemented in \texttt{pair\_certificates.py},
are exact over the indicated number field. For example, division by a
nonzero field element is multiplication by its other three conjugates
followed by division by their product with the original element.
No approximation of the roots of $B$ is needed.

Write $J=N/B$. Equation \eqref{cert} gives the map
\[
 (x_0,Y)\longmapsto
 \left(\frac{J(x_0)}{\alpha^2},\frac{J'(x_0)Y}{\alpha^3}\right).
\]
It extends between smooth projective curves, fixes the origin since
$J=X_0+O(X_0^{-1})$, and has degree $d$ by the degree on abscissas.
A morphism of elliptic curves preserving the origin is a
homomorphism. Here the degree follows by composing with the two
degree-two abscissa maps and using $\gcd(N,B)=1$.
In particular our map is an endomorphism and pulls $\eta_{t_0}$ back to
$\alpha\eta_{t_0}$. Before rescaling, $J$ is the normalized quotient
by its kernel. Indeed the differential of the map before rescaling
is one, and the remaining normalized isomorphism between short equations
is the identity. By V\'elu's formula \cite{velu},
\[
 J(P)=x_0(P)+\sum_{U\ne0 \text{ in the kernel}}
                 (x_0(P+U)-x_0(U)).
\]
One can check the formula by subtracting its right side from $J$.
The difference is invariant under translation by the kernel, so its
only possible poles are translates of the origin. At the origin
$J-x_0=O(1/x_0)$ and each difference in the sum vanishes. Hence the
difference is regular everywhere and zero at the origin.
In the polynomial $B$ a pair $\pm U$ contributes a double root and a
nonzero point of order two contributes a simple root, by the ramification
of the abscissa map. Thus $\sum_{U\ne0}x_0(U)=-b_1=\rho$.
Translations act trivially on first cohomology by the product
calculation in Section~\ref{matrix}. In fact, restricting addition
to $P\mapsto(P,U)$ pulls back its two components by the identity
and a constant map. Translations also preserve $\eta_{t_0}$,
since this is an invariant differential. To use the identity of
meromorphic differentials in cohomology, one may remove all their
poles and compare the regular forms there. Over characteristic zero
restriction to this open is injective in degree one. Indeed a class
trivial there has a rational primitive on that open in any local
trivialization of its \v Cech cocycle. More explicitly, write the
restricted cocycle as $(db_i,b_j-b_i)$ on the restricted affine
charts, still affine since only finitely many points are removed.
Each $b_i$ extends across each omitted point of its chart because
its differential is regular and a pole of positive order would
give a pole of one higher order in characteristic zero. The
coboundary thus holds on the entire curve. Each of the $d$ translated terms
$x_0(P+U)\eta_{t_0}$ therefore gives the same class, and
the constant terms sum to $-\rho\eta_{t_0}$. The pullback of
$x_0\eta_{t_0}$ is consequently
\[
 \frac{J}{\alpha}\eta_{t_0}
  \ \sim\ \frac{d x_0-\rho}{\alpha}\eta_{t_0}
  =(-\alpha x_0-\rho/\alpha)\eta_{t_0},
\]
where $\sim$ denotes equality of cohomology classes and
$d x_0$ in the numerator means the integer $d$ times $x_0$. Inserting \eqref{gm}, the required
second eigenvalue equation is
\[
 (u_{t_0}-\ell_0)\alpha-j_{t_0}\rho/\alpha
       =-\alpha(u_{t_0}-\ell_0).
\]
It gives $\ell_0=u_{t_0}+j_{t_0}\rho/(2d)$, yielding the table.
\end{proof}

\subsection{Moving both arguments to the common curve}
For $v=s,z$ use an isogeny $g_v:E_v\to E_{\lambda_0}$.
In the following table $k_v$ is its multiplier on the regular
differential, $l_v$ its multiplier on the second eigenline, and
$m_v=\theta_v\log k_v$ along the indicated family of maps.
Each parameter is varied separately for this calculation.
\[
\begin{array}{c|c|c|c|c}
 v&\text{row}&k_v&l_v&m_v\\\hline
 s&43&\ii&-\ii z/s&0\\
 s&44,46,47&\ii(1+a)&-k_s(1-s)/(2a)&a/(2(1+a))\\
 z&43,44,46&1&1&0\\
 z&47&1+b&2k_z(1+b)/(1-b)&b/(2(1+b))
\end{array}
\]
Define
\begin{equation}\label{ell}
 \ell_v=\ell_0 k_v/l_v-m_v,\qquad
 \nu_v=e_v-\ell_v\eta_v.
\end{equation}
We verify the two diagonal pullbacks $g_v^*\eta_{\lambda_0}=k_v\eta_v$
and $g_v^*\nu_{\lambda_0}=l_v\nu_v$.
The reflection $X\mapsto1-X,\ Y\mapsto\ii Y$ has multiplier $\ii$.
For $v=a^2$, quotient by the point $(0,0)$ using
\[
 \widehat X=X+a^2/X-1-a^2,\qquad
 \widehat Y=(1-a^2/X^2)Y .
\]
Since $\widehat X=Y^2/X^2$ and
$\widehat X+(1\pm a)^2=(X\pm a)^2/X$, we get
\[
 \widehat Y^2=\widehat X
          (\widehat X+(1-a)^2)(\widehat X+(1+a)^2).
\]
The differential is unchanged. Scaling the coordinates by
$-1/(1+a)^2$ and $\ii/(1+a)^3$, respectively, gives the parameter
$((1-a)/(1+a))^2$ with multiplier $\ii(1+a)$. This is a degree-two
map by its abscissa. Replacing $a$ by $b$ and following by reflection
with multiplier $-\ii$ gives the last row.
For a target parameter $t_0=t_0(v)$, applying \eqref{chainrule} to the regular
pullback gives
\[
 (\theta_v\log t_0)\,g_v^* e_{t_0}
       = k_v e_v+k_v m_v\eta_v .
\]
The logarithmic derivatives for reflection, the degree-two quotient,
and the reflected quotient are $-s/z,-2a/(1-s)$ and
$(1-b)/(2(1+b))$. Hence $l_v=k_v/(\theta_v\log t_0)$, and subtraction
of $\ell_0 k_v\eta_v$ proves the assertion by \eqref{ell}.
All the displayed multipliers are units and the $\ell_v$ are integral
for $p>17$.

\subsection{The two possible matrices}
Write $(\eta_0,\nu_0)=(\eta_{\lambda_0},\nu_{\lambda_0})$,
$M_0=M_{\lambda_0}$. A superscript $\sigma$ on a vector denotes
the corresponding vector on the conjugate curve. Work over an
unramified valuation ring $\mathcal O$ containing the radicals above.
All equalities involving $M_v$ or its entries from here on are in $\mathcal O/p^2\mathcal O$,
with target lift $\sigma v$ at each argument $v$. The endomorphism
$\psi$ of Lemma~\ref{eig}, the isogenies used here and their duals
extend over $\mathcal O$ by good reduction and the N\'eron mapping
property \cite[Chap.~IV]{advanced}. Identities of their pullbacks
in characteristic zero persist integrally by freeness, and hence
modulo $p^2$.

For such a homomorphism $j:E_v\to E_w$, on the special fibre one has
$j V_v^{\rm geom}=V_w^{\rm geom}j^{(p)}$ where $V^{\rm geom}$ here
denotes Verschiebung. Indeed both sides give $[p]j$ after precomposition
with relative Frobenius on $E_v$, which is faithfully flat. The twist
$j^{(p)}$ is the reduction of $j^\sigma$, since $\sigma$ induces
the $p$th power map on the residue field. Functoriality of the
square-zero pullback and the common factor $I$ give
\[
 M_v j^*=(j^\sigma)^*M_w .
\]
Now take $j=\psi$. The two eigenvalues of $\psi^\sigma$ are
$\sigma\alpha=\chi\alpha$ and $-\sigma\alpha$.
We have $M_0\psi^*=(\psi^\sigma)^*M_0$. Thus $M_0\eta_0$ lies on the
$\alpha$-eigenline of $(\psi^\sigma)^*$. This is the first line for
$\chi=1$ and the second for $\chi=-1$. The other image lies on the
opposite line since $2\alpha$ is a unit. Denote
the resulting coefficients by $U,H,V_0,C_0$ as follows.
\[
\begin{array}{c|cc|c}
 & M_0\eta_0&M_0\nu_0 &\text{determinant relation}\\\hline
 \chi=1&U\eta_0^\sigma&H\nu_0^\sigma&UH=pJ_0\\
 \chi=-1&V_0\nu_0^\sigma&C_0\eta_0^\sigma&V_0 C_0=-pJ_0
\end{array}
\qquad
 J_0=\frac{1-\sigma\lambda_0}{1-\lambda_0}.
\]
The determinants follow from \eqref{det}, since changing $e$ to
$\nu$ has determinant one. The coefficients are integral because all
basis changes are integral. By \eqref{row1}--\eqref{row2} the
$e^\sigma$ coefficient in each column is divisible by $p$.
It remains so for $M_0\nu_0$ by linearity. In the split case
this gives $p\mid H$. Since $J_0$ is a unit, $UH=pJ_0\ne0$
modulo $p^2$, forcing $U$ to be a unit. In the inert case the
same observation gives $p\mid V_0$ and $C_0$ a unit.

Use $U_v,H_v,V_v,C_v$ for the respective coefficients at $v=s,z$.
The identity $M_vg_v^*=(g_v^\sigma)^*M_0$ gives
\begin{align}
 U_v&=\frac{\sigma k_v}{k_v}U,&
 H_v&=\frac{\sigma l_v}{l_v}H \qquad &&(\chi=1),\label{diag}\\
 V_v&=\frac{\sigma l_v}{k_v}V_0,&
 C_v&=\frac{\sigma k_v}{l_v}C_0 &&(\chi=-1).\label{anti}
\end{align}
For example the first equation in \eqref{anti} follows by comparing
$k_v V_v\nu_v^\sigma$ with $V_0(\sigma l_v)\nu_v^\sigma$.
The distinction between the numerator and denominator in these ratios
will determine the signs of the weighted sums.

\section{The unweighted sums}\label{traces}

\subsection{The product to first order in the variable}
We prepare one formula for the values and their derivatives. Put
\[
 \mathcal G=\frac{1+y}{1+\sigma y},\qquad
 \mathcal L=\frac{\sigma y}{2(1+\sigma y)}.
\]
In derivatives, $\sigma y,\sigma s,\sigma z$ denote fixed target
values at the centres. Vary $y$ by $y\mapsto y(1+\delta)$ with
$\delta^2=0$, keeping $x$ fixed. By \eqref{param} this multiplies
$s,z$ by $1+\delta$. Then Lemma~\ref{legfact} gives
\begin{equation}\label{first}
 U_p(t,x)\equiv\mathcal G
 \left[A(s)A(z)-\mathcal L\{Q_sA(z)+A(s)Q_z\}\right]\pmod{p^2},
\end{equation}
including the linear term in $\delta$.

To verify the precision put $\Delta_v=v^p/(\sigma v)-1$ for
$v=s,z,y$. All three quantities, including their linear terms, are
divisible by $p$. Proposition~\ref{mat} and the definition of $Q_v$ give
\[
 A^*(v)=(1+\Delta_v/2)A(v)-Q_v/2 .
\]
Since $sz=y^2$ we have $(1+\Delta_s)(1+\Delta_z)=(1+\Delta_y)^2$.
Hence the product of the reversed polynomials is congruent to
\[
 \frac{y^p}{\sigma y}A(s)A(z)-\tfrac12(Q_s A(z)+A(s)Q_z).
\]
For the first term in \eqref{factor}, combined with the main part of
this product, use the exact identity
\[
 \frac{1+y^{2p}/(\sigma y)}{(1+y^p)^2}
   -\frac1{1+\sigma y}
 =\frac{(y^p-\sigma y)^2}{(\sigma y)(1+y^p)^2(1+\sigma y)}.
\]
For the other terms one can replace $y^p$ by $\sigma y$ because both
$Q_s,Q_z$ are divisible by $p$. This proves \eqref{first}.

At a split prime comparison with \eqref{row1} gives
$A(v)\equiv U_v$ and $Q_v\equiv0\bmod p^2$. At an inert prime
$V_v\nu_v^\sigma=V_v(e_v^\sigma-(\sigma\ell_v)\eta_v^\sigma)$
gives $A(v)\equiv-V_v\sigma\ell_v$ and $Q_v\equiv V_v$.
Both are divisible by $p$ at the centre. In particular \eqref{first}
implies
\begin{equation}\label{unw}
 S\equiv
 \begin{cases}
 \mathcal G\,(\sigma k_s/k_s)(\sigma k_z/k_z)U^2&(\chi=1),\\
 0&(\chi=-1)
 \end{cases}\pmod{p^2}.
\end{equation}

\subsection{The norm in the split case}
Suppose $\chi=1$. Choose a map
$g:E_{\lambda_0}\to E_{\sigma\lambda_0}$ of degree $c$
with $g^*\eta_0^\sigma=\kappa\eta_0$. For $D=7$ use the identity
when $T=1$ and reflection when $T=-1$, so $\kappa^2=T$.
For $D=5,11$ we have $\lambda_0=z$. Direct conjugation of $b^2$
gives the table in the indicated order of $(R,T)$.
\[
\begin{array}{c|rrrr}
 &(+,+)&(+,-)&(-,+)&(-,-)\\\hline
 D=5 &z&1/s&1/z&s\\
 D=11&z&1/z&s&1/s
\end{array}
\]
According to this value, use
\[
\begin{array}{c|rrrr}
 \sigma\lambda_0&z&1/z&s&1/s\\\hline
 c&1&1&2&2\\
 \kappa^2&1&z&-(1+b)^2&-s(1+b)^2
\end{array}
\]
Indeed inversion $v\mapsto1/v$ scales $X$ and $Y$ by
$1/v$ and $1/v^{3/2}$, so the squared multiplier is $v$.
To go from $z$ to $s$ use the degree-two map of
Section~\ref{cm} with $b$ in place of $a$, since
$a=(1-b)/(1+b)$. The last map is that quotient followed by inversion.

Let $\widehat g$ be the dual of $g$ and reduce it to the special fibre.
The endomorphism $\pi=\widehat g\circ F$ of the reduced curve has degree
$cp$. It commutes with the reduction of the endomorphism of
Lemma~\ref{eig}. Indeed, in characteristic zero $g$ intertwines
that endomorphism with its conjugate, since $\sigma\alpha=\alpha$
and the two compositions have the same differential. This suffices
because a nonzero homomorphism of elliptic curves in characteristic
zero is separable. The same argument applies to $\widehat g$.
Reduction and naturality of relative Frobenius yield the commutation.

Here is a direct calculation placing $\pi$ in
$K=\Q(\sqrt{-d})$. Write $\psi$ also for the reduced endomorphism.
Its square is $[-d]$, since the equality follows from the differential
in characteristic zero and survives reduction. Thus $\Q[\psi]$ in the
rational endomorphism algebra is isomorphic to $K$, by irreducibility
of $X^2+d$ over $\Q$. Identify $\psi$ with $\sqrt{-d}$.
For any endomorphism $u$ write $\widehat u$ for its dual, with the
dual of zero taken to be zero. Additivity of the dual and the degree
identity \cite[Chap.~III, \S6]{silver} give
\[
 u+\widehat u=[t(u)],\qquad
 t(u)=\deg(1+u)-1-\deg u .
\]
Indeed, expand $(1+u)(1+\widehat u)=[\deg(1+u)]$ and use
$u\widehat u=[\deg u]$. Hence $\widehat\pi=[t(\pi)]-\pi$
commutes with $\psi$, while $\widehat\psi=-\psi$ by
$\psi^2=[-d]$ and $\deg\psi=d$. Suppressing brackets on integer
endomorphisms, we find
\[
 t(\psi\pi)=\psi\pi-\widehat\pi\psi=\psi(\pi-\widehat\pi),
 \qquad 2\pi=t(\pi)-\frac{\psi}{d}t(\psi\pi).
\]
This proves $\pi\in K$ directly. Duality is quadratic conjugation on
$K$, so $\pi$ has norm $cp$ and satisfies the monic integral equation
$\pi^2-t(\pi)\pi+cp=0$.

We now work directly modulo $p^2$. Both $\pi$ and $\widehat\pi$
commute with $\psi$, so their pullbacks preserve the first eigenline
of $\psi^*$, as $2\alpha$ is a unit. Denote the corresponding
scalars by $b_1',b_2'$, respectively. Put $A_0=t(\pi)$.
By \eqref{addpull} and functoriality applied to
$\pi+\widehat\pi=[A_0]$ and $\pi\widehat\pi=[cp]$,
\[
 b_1'+b_2'=A_0,\qquad b_1'b_2'=cp
        \qquad\text{in }\mathcal O/p^2\mathcal O .
\]
Reduction of $\pi^*=F^*\widehat g^*$ modulo $p$ kills the regular
differential, because the pullback by $\widehat g$ is regular and
the differential of relative Frobenius vanishes. Hence $p\mid b_1'$.
On the other hand $\widehat\pi=Vg$ on the special fibre, so
\[
 \widehat\pi^*\eta_0=g^*V^*\eta_0=I U g^*\eta_0^\sigma
                       =I U\kappa\eta_0 .
\]
Thus $b_2'=I\kappa U$. Since $(b_1')^2=0$ at this precision,
squaring the sum and subtracting twice the product gives
\begin{equation}\label{norm}
 \kappa^2 U^2\equiv A_0^2-2cp\pmod{p^2}.
\end{equation}

For $d=10,22$ the integers of $K$ are $\Z[\sqrt{-d}]$.
If $c=1$ write $\pi=X+Y\sqrt{-d}$. If $c=2$, its rational
coefficient must be even by the norm equation, so write
$\pi=2X+Y\sqrt{-d}$. For $d=7$ one might have
$\pi=(u+v\sqrt{-7})/2$ with $u,v$ odd. But
$u^2+7v^2\equiv0\bmod8$ would give an even norm. Hence in all cases
\[
 \pi=cX+Y\sqrt{-d},\qquad p=cX^2+(d/c)Y^2,\qquad A_0=2cX .
\]
The square $X^2$ is independent of the representation. In the maximal
order every ideal of norm $cp$ is one of the two conjugate primes above
$p$, multiplied when $c=2$ by the unique ramified ideal of norm two.
Indeed $p$ splits since $\chi=1$ and the discriminant for
$d=10,22$ is $-4d$, divisible by $2$. Unique factorization of
ideals now leaves just these two choices. The only units are $\pm1$. This proves the assertion by applying it
to the principal ideals of the elements in the representations.

It follows from \eqref{norm} that $U^2\equiv cL_c/\kappa^2\bmod p^2$,
since $(2cX)^2-2cp=c(4cX^2-2p)$.
The factor multiplying $L_c$ in \eqref{unw} is therefore
\[
 \mathcal G\,\frac{\sigma k_s}{k_s}\frac{\sigma k_z}{k_z}
                       \frac{c}{\kappa^2}.
\]
Substitution of $I=T$ for $D=7$ and $I=RT$ otherwise
gives its values
\[
\begin{array}{c|rrrr}
 &(+,+)&(+,-)&(-,+)&(-,-)\\\hline
 43\mathrm a,\ 43\mathrm b,\ 46\mathrm b,\ 47\mathrm b&1&1&1&1\\
 44\mathrm a,\ 47\mathrm a&1&1&-1&-1\\
 44\mathrm b,\ 46\mathrm a&1&-1&1&-1
\end{array}
\]
in the same order of $(R,T)$. For instance, for $44\mathrm a$
and $(R,T)=(-,+)$ one has $I=-1$, $\sigma w=1/w$,
$\sigma f=-1/f$, $\sigma g=1/g$ in the original radical
parametrization. Thus $\sigma a=-1/a$, $k_z=1$ and $\kappa^2=z$.
It follows that $\mathcal G=w$ and
$(\sigma k_s)/k_s=-(1-1/a)/(1+a)=b/a$.
The product is $wb/(az)=-1$.
Together with the inert case of \eqref{unw} this reduces
Theorem~\ref{thtr} to the elementary checks of Section~\ref{small}.

\section{Proof of the weighted evaluations}\label{weights}

\subsection{Cancellation of the main term}
Write $D_y=\theta_y$ for differentiation with $x$ fixed.
Equation \eqref{param} gives $D_y\log t=(1-y)/(1+y)$, so
\[
 W=(N_y D_y+Q)U_p(t,x),\qquad N_y=P(1+y)/(1-y)
\]
at the chosen argument. The key identity in characteristic zero is
\begin{equation}\label{cancel}
 P\big\{y+(1+y)(\ell_s+\ell_z)\big\}+Q(1-y)=0 .
\end{equation}
Here are details for checking it independently of either sum.
By \eqref{ell} the sum of the two coefficients is, in order,
\[
\begin{array}{c|l}
43&(1-s/z)\ell_0\\
44,\ 46&(1-2a/(1-s))\ell_0-a/(2(1+a))\\
47&\big((1-b)/(2(1+b))-2a/(1-s)\big)\ell_0
       -a/(2(1+a))-b/(2(1+b)).
\end{array}
\]
For $y=w$ multiply each entry by $1+w$. Substitution of
Lemma~\ref{eig} gives respectively
\[
 \frac{224-241w}{17},\qquad \frac{11-31w}{20},\qquad
 \frac{32-37w}{5},\qquad \frac{7-41w}{34}.
\]
For example, in row 43 we have
$s/z=(8+3\gamma)^2$ and
$(1-s/z)(15/2-20\gamma/7)=15$.
In rows 44 and 46 one can use $1-a=b(1+a)$ to remove the
factor $1-s=b(1+a)^2$. The four expressions above give
\eqref{cancel} for part a by substitution. For part b multiply
the same entries by $1-w$ instead. Equivalently, replace the four
displayed expressions by their products with $(1-w)/(1+w)$.
Using $w+w^{-1}=m/16-2$ with $m$ from part a gives
\[
 \frac{256+271w}{15},\qquad\frac{2+5w}{3},\qquad
 \frac{427+493w}{66},\qquad\frac{5+29w}{24}.
\]
These are \eqref{cancel} with $y=-w$.

\subsection{Differentiating without division by a period}
For $v=s,z$ put $A_v=A(v)$, with a dot denoting $\theta_v$ on
$A_v,Q_v$. In particular \eqref{row2} is used with fixed target.
Inserting $e_v=\nu_v+\ell_v\eta_v$ into the two possible matrices
gives the following table modulo $p^2$.
\[
\begin{array}{c|rrrr}
 &A_v& Q_v&\dot A_v&\dot Q_v\\\hline
 \chi=1&U_v&0&\ell_v U_v-(\sigma\ell_v)H_v&H_v\\
 \chi=-1&-(\sigma\ell_v)V_v&V_v&
               C_v-\ell_v(\sigma\ell_v)V_v&\ell_v V_v
\end{array}
\]
For example, in the split row
$M_v e_v=\ell_v U_v\eta_v^\sigma+H_v\nu_v^\sigma$.
Writing $\nu_v^\sigma=e_v^\sigma-(\sigma\ell_v)\eta_v^\sigma$
proves both derivative entries. In the inert row interchange the
two target eigenlines.

Set $L_v=\sigma\ell_v+\mathcal L$ locally in this section.
The derivative of the bracket in \eqref{first} is
\[
 \dot A_sA_z+A_s\dot A_z-
 \mathcal L(\dot Q_s A_z+Q_s\dot A_z+\dot A_s Q_z+A_s\dot Q_z).
\]
For $\chi=1$ it equals
\[
 (\ell_s+\ell_z)U_s U_z-L_s H_s U_z-L_z H_z U_s .
\]
Now $D_y\mathcal G/\mathcal G=y/(1+y)$. Thus the coefficient of
$\mathcal G U_s U_z$ in $W$ is
$N_y(y/(1+y)+\ell_s+\ell_z)+Q=0$ by \eqref{cancel}.
For $\chi=-1$ both $A_v$ and $Q_v$ are divisible by $p$,
and so is $\dot Q_v$. The surviving terms are
$-L_s V_s C_z-L_z V_z C_s$. In this case the bracket itself already
vanishes modulo $p^2$. We have proved
\[
 W\equiv-N_y\mathcal G
 \begin{cases}
 L_s H_s U_z+L_z H_z U_s&(\chi=1),\\
 L_s V_s C_z+L_z V_z C_s&(\chi=-1)
 \end{cases}\pmod{p^2}.
\]
This step explains why the vanishing of the unweighted sums at inert
primes does not imply that the linear weights vanish to the same order.

\subsection{Evaluation of the characters}
Apply \eqref{diag}, \eqref{anti} and the determinant relations.
The coefficient of $p$ in the last display is the reduction of
the following algebraic number.
\begin{equation}\label{coef}
 -N_y\mathcal G J_0
 \begin{cases}
 \displaystyle
 L_s\frac{\sigma l_s}{l_s}\frac{\sigma k_z}{k_z}
 +L_z\frac{\sigma l_z}{l_z}\frac{\sigma k_s}{k_s},&\chi=1,\\[6pt]
 \displaystyle
 -L_s\frac{\sigma l_s}{k_s}\frac{\sigma k_z}{l_z}
 -L_z\frac{\sigma l_z}{k_z}\frac{\sigma k_s}{l_s},&\chi=-1 .
 \end{cases}
\end{equation}
For the sign computation let $e=4$ in row $46\mathrm a$, $e=2$
in row $47\mathrm a$ and $e=1$ elsewhere. The following are the exact
values of $e$ times \eqref{coef}. The three signs index $(I,R,T)$,
in that order.
\[
\begin{array}{c|rrrr|rrrr}
 &+++&++-&+-+&+--&-++&-+-&--+&---\\\hline
43\mathrm a&-224&-224&-224&-224&-352&-352&-352&-352\\
43\mathrm b&-256&-256&-256&-256&-128&-128&-128&-128\\
44\mathrm a&-11&-11&21&21&-21&-21&11&11\\
44\mathrm b&-2&2&-2&2&-2&2&-2&2\\
46\mathrm a&-128&138&-128&138&-138&128&-138&128\\
46\mathrm b&-427&-427&-427&-427&-427&-427&-427&-427\\
47\mathrm a&-14&-14&14&14&-32&-32&32&32\\
47\mathrm b&-5&-5&-5&-5&-11&-11&-11&-11
\end{array}
\]
For reproducibility, each entry can be computed by replacing
$\beta,\gamma,\ii$ in the conjugated quantities by
$R\beta,T\gamma,I\ii$. Take the first branch if $IT=1$ for $D=7$
or $IRT=1$ for $D=5,11$, and the second branch otherwise.
Cancel $\ii$ in the ratios. For any remaining denominator $x$ in
$\Q(\beta,\gamma)$ multiply both numerator and denominator by
$x(-\beta,\gamma)x(\beta,-\gamma)x(-\beta,-\gamma)$, and replace
$\beta^2,\gamma^2$ by $2,D$. These steps give the integer entries
of the table with zero coefficients of $\beta,\gamma,\beta\gamma$.

As a worked inert case, consider $43\mathrm a$, $I=-1$, $T=1$.
Here $\mathcal G=J_0=1$, $\mathcal L=-1/30$, $N_y=15$.
Set $r_0=s/z$. The ratios in the second branch are
$1/r_0$ and $r_0$. Hence the coefficient is
\[
 15\big((r_0-1)\ell_0+(r_0+r_0^{-1})\mathcal L\big).
\]
Now $r_0+r_0^{-1}=1/(sz)-2=254$ and
$(1-r_0)\ell_0=15$, so this gives $15(-15-254/30)=-352$.
Finally divide the rows by $e$ and compare with the character formulas
of Theorem~\ref{thwt}. This completes the proof for $p>17$.

\section{The small primes}\label{small}
For each permitted argument the table gives
$(S\bmod p^2,W/p\bmod p)$ with representatives starting at zero.
We include the unweighted residue even when $p\mid d$ and no
unweighted statement was made. A dash means $p\mid m$.
\[
\begin{array}{c|rrr rrr}
 &3&5&7&11&13&17\\\hline
43\mathrm a&-&-&(42,5)&(115,0)&(0,10)&(0,14)\\
43\mathrm b&(0,1)&(0,4)&(42,5)&(115,4)&(0,4)&-\\
44\mathrm a&-&(5,1)&(43,0)&(18,0)&(163,8)&(0,6)\\
44\mathrm b&(0,2)&-&(6,2)&(103,9)&(163,2)&(0,2)\\
46\mathrm a&-&(0,3)&(0,4)&-&(18,2)&(0,9)\\
46\mathrm b&(0,2)&-&(0,0)&(110,2)&(151,2)&(0,15)\\
47\mathrm a&-&(0,2)&(42,5)&(6,5)&(0,7)&(0,10)\\
47\mathrm b&(0,1)&(0,0)&(42,3)&(115,0)&(0,8)&-
\end{array}
\]
There are $38$ admissible entries. In six of these $p\mid d$.
In fact the four entries with $D=7$ at $p=7$ give $S=42\bmod49$,
while $44\mathrm a$ at $p=5$ gives $5\bmod25$ and $46\mathrm b$
at $p=11$ gives $110\bmod121$. Thus extending the inert value zero
to the ramified cases would be incorrect.

Here are the precise finite operations behind the table.
Start with $B_0=1$ and use $B_{j+1}=2(2j+1)B_j/(j+1)$ in
integers. Initialize $(s_p,w_p)=(0,0)$ and for $j=p-1,\ldots,0$
form
\[
 (s_j,w_j)=m^{-1}(s_{j+1},w_{j+1})+
        (1,Pj+Q) B_j\sum_{i=0}^jB_i^2 B_{j-i}x^{j-i}\pmod{p^2}.
\]
This is Horner evaluation, so the first component of the table is
$s_0$, and $w_0$ is a multiple of $p$ in every case. For example,
$43\mathrm b$ at $p=3$ has $m\equiv1$, $x\equiv0\bmod9$.
The three unweighted terms reduce to $1,8,0$, and weighting gives
$-256-241\cdot8\equiv3\bmod9$.
The representations used for the split entries here are
$11=2^2+7$, $7=2+5$, $11=1+10$, $13=2\cdot2^2+5$
and $13=2+11$. Comparing the residues with both tables in the
introduction completes the proofs.

\clearpage
\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{VI_Legendre/}. The finite computations are supplementary and do not certify the general proofs.

We used Python 3.12.16, \texttt{python-flint} 0.9.0 and SymPy 1.14.0. With
assertions enabled, the commands from the directory of the source are
\begin{verbatim}
python pair_certificates.py
python pair_checks.py
python matrix_checks.py
python functorial_checks.py
python first_order.py
\end{verbatim}
Each output can be compared to the file with the same base name
and the extension \texttt{.txt}. The fourth script runs a separate
matrix calculation modulo $p^2$ for $39$ primes from $19$ through $199$.
For each of the four pairs, eight sign choices and two source arguments,
it compares the two compositions expressing functoriality. Of the
$2496$ comparisons, $1296$ are split and $1200$ inert. The script also
checks the determinant and the predicted diagonal or antidiagonal form.
These tests check the normalization of the maps in the proof.

\subsection{Exact identities}
The accompanying file \texttt{pair\_certificates.py} implements the
three exact polynomial certificates and all character substitutions.
It uses Python and the rational type \texttt{fmpq} of
\texttt{python-flint}. Its function \texttt{eigen} constructs the
polynomials, checks coprimality and the complete identity \eqref{cert},
and returns the second eigenline. Its function \texttt{audit} checks
the changes of arguments, cancellation, and the signs in both
evaluations.

\subsection{Direct sums and polynomial checks}
The file \texttt{pair\_checks.py} uses only the Python
standard library and directly evaluates the two sums for all eligible
odd primes through $499$. This gives $742$ checks of $W$ and
$736$ of $S$. It also checks the cleared identity \eqref{factor}
coefficient by coefficient through $p=31$ using interpolation at
$x=0,\ldots,p-1$, where the differences of distinct nodes are units.

\subsection{Matrix and cusp checks}
The independent file \texttt{matrix\_checks.py} verifies
Lemma~\ref{wrons} for all odd primes through $499$ and tests both
$\tau=v^p$ and $\tau=v^p+p$ at every integer $2\le v<p$. Omitting
the chain rule term changes the determinant in $40584$ of the $42692$
tests. Of the $21346$ centres before selecting a lift, $1054$ satisfy
$A(v)\equiv0\bmod p$. Thus $2(21346-1054)=40584$ failures are expected
because the resulting difference
is $-pA(v)^2$ modulo $p^2$. The script also checks \eqref{bq} and \eqref{other}
through degree $3p$ in $q$ for $19\le p\le59$ using the theta series
\[
 \Theta(q)=1+2\sum_{n\ge1}q^{n^2},\qquad
 v(q)=16q\left(\frac{\sum_{n\ge0}q^{n(n+1)}}{\Theta(q)}\right)^4 .
\]
The test first checks $L(v(q))=\Theta(q)^2$ to that precision.
It then computes $\varphi$ by exponent substitution $q\mapsto q^p$,
and $v(q)^p$ by multiplication, retaining their difference modulo $p^2$.

\newpage
\subsection{Independent sign and transport checks}
The file \texttt{first\_order.py} checks five rational identities from
the two-chart calculation in Section~\ref{matrix} with SymPy.
It computes $-4(e_2-e_1)$ and $-4(e_3-e_1)$ directly from the Tate
series and compares them with $\Theta(q)^4$ and $v(q)\Theta(q)^4$
through degree $512$, using the infinite product for $v$.

For an additional sign test take $v$ integral, $2\le v<p$, and
$\tau=v$. Let $a_p=p+1-\#E_v(\F_p)$. The trace predicted for
$M_{v,v}$ is $I a_p$ modulo $p^2$. To see this, identify the two
special fibres. The endomorphism $1-F$ has differential the identity
and kernel $E_v(\F_p)$ over the algebraic closure. Thus its degree is
$\#E_v(\F_p)$. Expanding $(1-F)(1-V)$ gives $F+V=[a_p]$.
Put $N=V^*$. Equation~\eqref{addpull} gives
$N^2-a_p N+p\,\mathrm{id}=0$. Also $\det N=p$ by \eqref{det}.
Subtracting the Cayley--Hamilton identity gives
$(\operatorname{tr}N-a_p)N=0$. Some entry of $N$ is a unit,
since otherwise its determinant would vanish modulo $p^2$.
Hence $\operatorname{tr}M_{v,v}=I a_p$ as claimed.

Using $a_p=-\sum_{x\in\F_p}\leg{x(x-1)(x-v)}p$ independently
of the matrix, the script verifies this trace for all $21302$
centres at the $88$ primes $19\le p\le499$. There are $1047$
zero traces. Omitting $I$ makes $10408$ comparisons fail.
These finite tests of the general identities serve only to detect
arithmetic or transcription errors. Only the explicitly bounded
polynomial, character and small-prime calculations enter the proof.

\subsection{Quadratic base fields}
The program \path{quadratic.py} uses the unramified quadratic
rings $(\Z/p^2\Z)[t]/(t^2-D)$ for $(p,D)=(19,2),(23,5),(29,2)$
and $(31,3)$. For the $2590$ nonrational residue parameters it
checks reflection and the degree-two map separately. Conjugation
sends $t$ to $-t$. Omitting the character of $\ii$ in the reflection
introduces $1778$ errors in the matrix identities. The traces of the
two successive matrices multiplied together agree with point counts
over the quadratic fields, using the quadratic character of the norm.
This last comparison alone cannot distinguish the common sign
because its square is one.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.


\clearpage
\begin{thebibliography}{99}
\bibitem{sun} Z.-W. Sun, \emph{Open conjectures on congruences},
Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), no.~1, 1--99.
\href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}.
\bibitem{recentTail} Z.-H. Sun, \emph{Supercongruences for two truncations of a Ramanujan-type sum}, \href{https://hexagonmath.org/2612.12210v1}{Hexagon 2612.12210v1} (2026).
\bibitem{vhty} M. van Hoeij, W.-L. Tsai and D. Ye,
\emph{The modularity of Z.-W. Sun's conjectural formulas for $1/\pi$},
Proc. Amer. Math. Soc.,
\href{https://doi.org/10.1090/proc/17095}{doi:10.1090/proc/17095}.
Numbering as in \href{https://arxiv.org/abs/2410.19289v2}{arXiv:2410.19289v2}.
\bibitem{beukers} F. Beukers, \emph{Supercongruences using modular forms},
Algebra Number Theory \textbf{20} (2026), 1727--1768.
\href{https://doi.org/10.2140/ant.2026.20.1727}{doi:10.2140/ant.2026.20.1727}.
Numbering as in \href{https://arxiv.org/abs/2403.03301v3}{arXiv:2403.03301v3}.
\bibitem{digit} S. Pineda Montoya, \emph{Stationary digit transfer for factorial ratios and supercongruences at double Hasse roots},
\href{https://hexagonmath.org/2612.00906v1}{HexagonMath 2612.00906v1} (2026).
\bibitem{katz} N. M. Katz, \emph{The Eisenstein measure and $p$-adic interpolation},
Amer. J. Math. \textbf{99} (1977), 238--311.
\href{https://web.math.princeton.edu/~nmk/old/eismeasure.pdf}{Author's copy}.
\bibitem{advanced} J. H. Silverman,
\emph{Advanced Topics in the Arithmetic of Elliptic Curves},
Graduate Texts in Mathematics 151, Springer, 1994.
\href{https://doi.org/10.1007/978-1-4612-0851-8}{doi:10.1007/978-1-4612-0851-8}.
\bibitem{aez} G. E. Andrews, S. B. Ekhad and D. Zeilberger,
\emph{A short proof of Jacobi's formula for the number of representations
of an integer as a sum of four squares},
Amer. Math. Monthly \textbf{100} (1993), 273--276.
\href{https://arxiv.org/abs/math/9206203}{arXiv:math/9206203}.
\bibitem{bo} P. Berthelot and A. Ogus,
\emph{Notes on Crystalline Cohomology},
Princeton University Press, 1978.
\bibitem{stacks} The Stacks Project Authors, \emph{Crystalline cohomology},
\href{https://stacks.math.columbia.edu/tag/07MU}{Tag 07MU}
and \href{https://stacks.math.columbia.edu/tag/07MW}{Tag 07MW}.
\bibitem{silver} J. H. Silverman,
\emph{The Arithmetic of Elliptic Curves}, 2nd ed.,
Graduate Texts in Mathematics 106, Springer, 2009.
\href{https://doi.org/10.1007/978-0-387-09494-6}{doi:10.1007/978-0-387-09494-6}.
\bibitem{velu} J. V\'elu, \emph{Isog\'enies entre courbes elliptiques},
C. R. Acad. Sci. Paris S\'er. A--B \textbf{273} (1971), A238--A241.
\bibitem{repro} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,  \emph{Reproducibility materials for seven papers on binomial periods and supercongruences}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198}.
\end{thebibliography}
\end{document}